\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[letterpaper,hmargin=.96in,vmargin=.87in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage{xcolor,tikz}
\usetikzlibrary{arrows.meta}
\definecolor{ink}{HTML}{35465A}
\definecolor{sea}{HTML}{006D65}
\definecolor{blueink}{HTML}{214F8A}
\definecolor{clay}{HTML}{A74B1E}
\usepackage[hidelinks,unicode]{hyperref}
\hypersetup{pdftitle={Tuza's Conjecture Below 12/5 for K4-Free Graphs},
  pdfauthor={Matthew Teschke}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}[section]
\newtheorem{proposition}[lemma]{Proposition}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\code}[1]{\texttt{\small\detokenize{#1}}}
\newcommand{\SSR}{\mathrm{SSR}}
\newcommand{\SPR}{\mathrm{SPR}}
\newcommand{\PPP}{\mathrm{PPP}}
\newcommand{\I}{\mathcal I}
\newcommand{\casehead}[1]{\smallskip\noindent\emph{#1}\enspace}
\tikzset{pt/.style={circle,fill=ink,inner sep=1.65pt},
  gate/.style={sea,line width=1.15pt},
  single/.style={blueink,line width=1.2pt},
  spine/.style={ink,line width=1.8pt},
  rededge/.style={clay,dashed,line width=1pt},
  panel/.style={font=\small\bfseries,text=ink},
  tag/.style={font=\small,text=ink}}
\title{Tuza's Conjecture Below $12/5$\\for $K_4$-Free Graphs}
\author{Matthew Teschke}
\date{December 2026}

\begin{document}
\maketitle
\begin{abstract}
How many edges suffice to meet every triangle in a graph with no
four-clique? If the largest packing of edge-disjoint triangles has
size $\nu>0$, we show that fewer than $(1180505/492377)\nu$ edges
suffice. This brings the factor below $12/5$. We choose an optimal
family of single triangles and pairs sharing an edge, called books.
One cover takes the shared edge of every book.
A second cover uses a random cut and tries to omit edges of the single
triangles. The key is that two singles competing for an omission must
use a common book in every way they can escape the first cover.
Selecting at most four competitors per common book controls both costs.
We also give a shorter proof of the factor $27/11$, formalized in
Lean~4 from the graph definitions.
\end{abstract}

\section{Two covers of the same graph}

For a finite simple graph $G$, let $\nu=\nu(G)$ be the maximum number of
pairwise edge-disjoint triangles and $\tau=\tau(G)$ the minimum number of
edges meeting all triangles. The union of a maximum packing is a cover,
so $\nu\le\tau\le3\nu$. Tuza's conjecture, posed at Eger in 1981
\cite{eger,tuza}, asks whether $\tau\le2\nu$. The four-clique itself
has $\nu=1$ and $\tau=2$. We study graphs in which it is forbidden.

\begin{theorem}\label{th:main}
Every finite simple $K_4$-free graph satisfies $492377\,\tau\le1180505\,\nu$.
If $\nu>0$, then
\[
             492377\,\tau+1\le1180505\,\nu,\qquad
  \frac{1180505}{492377}=2.397563249\ldots <\frac{199}{83}<\frac{12}{5}.
\]
\end{theorem}

\begin{theorem}\label{th:lean}
Every finite simple $K_4$-free graph satisfies $11\,\tau\le27\,\nu$.
\end{theorem}

The factor $27/11=2.454545\ldots$ is $1/22$ below $5/2$.
Its proof stops before the common-book argument and averages over
vertex two-colorings alone. This allows a complete formal proof.

\begin{center}
\small
\begin{tabular}{@{}clll@{}}
\toprule
Theorem & Factor & Choice of omissions & Lean verification\\
\midrule
\ref{th:main} & $1180505/492377$ & Book loads and random priorities & Arithmetic implications\\
\ref{th:lean} & $27/11$ & A fixed independent set & Entire graph theorem\\
\bottomrule
\end{tabular}
\end{center}

The covers favor different groups. For each book the first cover
starts with just the shared edge, while the second may need several
edges. For a single triangle the cut is often cheaper. The difficulty
is to keep both savings when a triangle outside the family uses edges
from two groups.

\newpage
\subsection{Background and proof plan}

Krivelevich \cite{kriv} proved $\tau\le2\nu^*$ and $\nu^*\le2\nu$,
where $\nu^*$ permits nonnegative triangle weights of total load at most
one on each edge. He proved the integral conjecture for graphs without
a subdivision of $K_{3,3}$. Other cases include tripartite graphs
\cite{hk}, four-colorable graphs, odd-wheel-free graphs \cite{abt}, and graphs
of maximum average degree less than seven \cite{pul}. Haxell, Kostochka and
Thomass\'e \cite{hkt} obtained $\tau\le3\nu/2$ for $K_4$-free planar
graphs. For general graphs even positive density allows ratios
arbitrarily close to two, by Baron and Kahn \cite{bk}.

Haxell \cite{hax} proved the general factor $66/23$. Among the 2026
preprints, Yi \cite{yi}, Wang \cite{wang} and Vuong \cite{vuong}
give $63/22$, $165/59$ and $8/3$, respectively. Wang also gives a
Lean~4 formalization. Shi's unrefereed preprint \cite{shi} proposes
$49/20$ for all graphs. For $K_4$-free graphs Theorem~\ref{th:main}
improves on that factor by more than $49/20-12/5=1/20$.

We use the single and book objective of Shi \cite[Section~2]{shi}.
The switch and compatibility arguments, comparison of two covers,
priorities at single edges, grouping by a bipartite matching, and
common book of conflicting long demands also have precedents there
\cite[Lemmas~6.1--6.3 and Sections~11, 12 and 15]{shi}. We give all
the arguments needed here independently of any proposed bound. Our
main departure is to move from pairwise intersection of choices to a
single book appearing in \emph{every} option of both adjacent owners,
giving one set of loads across both covers.

Sections~\ref{sec:family} and~\ref{sec:options} develop the exchanges.
Section~\ref{sec:short} proves Theorem~\ref{th:lean}. For
Theorem~\ref{th:main} we start again at the choice of omissions.
Section~\ref{sec:cores} limits competition, Sections~\ref{sec:cut}
and~\ref{sec:weak} compute the cost of the random cover, and
Section~\ref{sec:seven} finishes the deterministic one.
Section~\ref{sec:finish} combines the two bounds, and
Section~\ref{sec:formal} describes the formal verification.

\section{An optimal family of triangles and books}\label{sec:family}

Fix a finite simple $K_4$-free graph $G$. Write $ab$ for an edge and $abc$
for a triangle. Disjointness of triangles means edge-disjointness.
A \emph{book} $ab[x,y]$ consists of the pages $abx,aby$ with
\emph{spine} $ab$. The edges $ax,bx$ are the two \emph{gates} of the
first page, each the other's \emph{mate}. Likewise $ay,by$ are mates.
The tips $x,y$ are distinct and nonadjacent, since $G$ is $K_4$-free. Thus the
book contains every edge on its four vertices.

Our groups are single triangles and books. Choose an edge-disjoint
family of $s$ singles and $a$ books maximizing $3s+4a$, then minimizing
$s+a$. The empty family is allowed. Keeping one page per book gives
a packing, so
\begin{equation}\label{eq:count}
                          d=\nu-s-a\ge0.
\end{equation}
A single meets any book in at most one vertex. Two gates of one book
can lie together in a triangle only with the spine. Call single edges
$\mathrm S$, spines $\mathrm B$, gates $\mathrm P$, and unused edges
$\mathrm R$ or \emph{red}. Strings of letters give edge types in any order.

\subsection{The exchange rule}\label{sec:rule}

Replacing a book by one page costs one point and frees both gates
of the discarded page. Hence there are no $\mathrm{RRR}$,
$\mathrm{PRR}$ or $\mathrm{PPR}$ triangles. At most two such replacements
would allow the insertion of a single worth three points. An
$\mathrm{SRR}$ triangle would turn a single into a book, gaining one.
Consequently every triangle containing red but no spine is an $\SSR$
or an $\SPR$. We call it a \emph{contact} on each of its single edges.
A contacted edge is a \emph{demand} of the single that owns it.
An $\SSR$ \emph{joins} two demands.

\begin{lemma}[Separation]\label{lem:sep}
Two triangles distinct from $abc$ on different edges of $abc$ are disjoint.
Of two distinct triangles on one edge $e$, at least one is disjoint
from any given triangle avoiding $e$.
\end{lemma}
\begin{proof}
In the first assertion a collision requires a common outside tip
adjacent to $a,b,c$. In the second the two tips over $e$ are
nonadjacent, whereas a triangle hitting both off $e$ contains both tips.
\end{proof}

\begin{lemma}[Recovery]\label{lem:recovery}
Fix any family and let $D$ consist of edges outside it. Suppose a packing
avoids all spines and each triangle in it has an edge in $D$ and an
unused edge outside $D$. We can gain at least one point per edge of
$D$ covered by the packing. In equality the group count is unchanged.
\end{lemma}
\begin{proof}
Process the triangles one at a time. At most one edge is occupied.
If none is occupied insert a single, gaining three for at most two
edges of $D$. If a gate is occupied, free it by shrinking its book
and insert a single, gaining two for one. If a single edge is occupied,
add a page there, gaining one for one without adding a group.
Only edges of the processed triangle can become newly occupied or
become spines, so the rule continues to apply.
\end{proof}

A single has at most two demands. Otherwise delete it and take a
contact on each edge. These are disjoint by Lemma~\ref{lem:sep}.
With the three deleted edges as $D$, each contact also has a free red
edge. Lemma~\ref{lem:recovery} recovers three points, and in a tie
we have one fewer group.

A single is \emph{strong} if two demands have at least two contacts
each. Call its third edge the \emph{blank}. Write $h$ for the number
of strong singles. Among the weak singles, let $u$ count those with
at most one demand and $v$ those with two. Thus $s=h+u+v$.
At every weak single choose an edge with the most contacts, called
the \emph{busiest} edge, breaking ties arbitrarily. Each of the $v$
has a remaining demand, called its \emph{secondary} demand, which has
exactly one contact (including ties at one contact each).

\subsection{What the first cover misses}

To \emph{buy} an edge means to include it in a cover. Start by buying
all spines, every edge of each weak single, and the two demands of
each strong single. This costs $2h+3(u+v)+a$. An \emph{option} is a
triangle consisting of a blank and two gates. The owner of that blank
is \emph{active}, and the two distinct books supplying the gates form
its \emph{option pair} for this triangle.

\begin{lemma}[Base cover]\label{lem:base}
The missed triangles are precisely the options and the $\PPP$ triangles.
\end{lemma}
\begin{proof}
All contacts are hit. It remains to exclude a triangle $abc$ of
three blanks, or of two blanks $ab,ac$ and a gate $bc$. Delete the
owners of its blanks, shrink the book at $bc$ if needed, and insert
$abc$. The points to recover and the released demands are as follows.
In the last column consecutive vertices describe the demand edges.
\begin{center}
\begin{tabular}{@{}llcl@{}}
\toprule
Blanks & Deleted singles & Deficit & Released demands\\
\midrule
Three & $abx,bcy,caz$ & $6$ & $a,x,b,y,c,z,a$\\
Two   & $abx,acy$     & $4$ & $b,x,a,y,c$\\
\bottomrule
\end{tabular}
\end{center}
By disjointness the extras $x,y,z$ are distinct and outside $abc$.
Each misses the opposite vertex of $abc$ by $K_4$-freeness. An internal
contact on these vertices must use two released demands at a vertex
of $abc$ and a red edge between extras. Take all such contacts.
They use distinct demands and distinct reds.

Every remaining demand has at least two outside tips. In the path
case, the book at $bc$ meets each deleted owner only at its own
terminal. To avoid the retained page, only the end demand at the spine
endpoint can hit a retained gate, and only one choice can do so. Discard
it if present.

Choose different tips on consecutive remaining demands. On paths
proceed greedily, starting at the shortened list if present. On an
intact six-cycle restrict each list to two tips. Alternate if the
lists coincide. Otherwise start with a tip absent from the preceding
list and proceed around the cycle. Nonincident demands with outside
tips cannot collide. All chosen contacts are disjoint and avoid $abc$.

With the released demands as $D$ and the red edges free,
Lemma~\ref{lem:recovery} recovers the deficit. A tie reduces the group
count, a contradiction.
\end{proof}

\section{Which options can occur together?}\label{sec:options}

We first locate the gate contacts of an active owner. We then bound
the cost of covering all options at one book and show how a join
restricts the options of both owners.

\begin{lemma}[Switch]\label{lem:switch}
Let $abx$ have option $abz$, with $az,bz$ in books $B_a,B_b$.
Both $ax$ and $bx$ have $\SSR$ contacts. An $\SPR$ on $ax$ must
use a gate at $a$ on the page of $B_a$ opposite $az$, and likewise
at $b$. There is at most one $\SPR$ in total.
\end{lemma}
\begin{proof}
Replace $abx$ by $abz$, shrinking the two books. The loss is two.
Take any contact on each demand. They avoid each other and $abz$ by
separation. They recover at least two by Lemma~\ref{lem:recovery}.
Process a prescribed $\SPR$ first. Its gate must now be an edge of
a single, since otherwise this first step gains at least two.
It must therefore be on a retained page. Of these books only $B_a$ meets $ax$,
and only at $a$, and likewise for $bx$. At most one gate of the
opposite page is incident there. If both demands had such a contact,
deleting just the owner and shrinking the two books to free these
gates would allow both contacts to be inserted, gaining $6-3-2=1$.
Each list has length at least two, proving the $\SSR$ assertion.

Taking one $\SSR$ on each side gives a tied optimum. Both steps must
be attachments to different surviving singles, since a second hit on
the same single would now hit a gate. The mates of $az,bz$ become red.
We call this replacement a switch.
\end{proof}

\begin{lemma}[Page restriction]\label{lem:page}
At most one gate per page occurs in options. Thus all options using
a specified book can be hit with at most two gates.
\end{lemma}
\begin{proof}
Suppose $J,K$ use the two gates of one page. They are disjoint by
separation on that page, so their owners $X,Y$ are different. Delete
$X,Y$, shrink the two books of $J$ and insert $J$. The loss is five
points and one group. Let $D$ consist of the four demands of $X,Y$
and the blank of $Y$, all now free. The triangle $K$ contains that blank and the
newly free mate of a gate of $J$. It suffices to pack $K$ with
contacts covering the four demands. Each contact has a free red edge,
so recovery contradicts optimality even in a tie.

We take $\SSR$ contacts at $X$. These avoid $K$ since neither single
edge of an $\SSR$ is a blank. Every contact of $Y$ avoids $K$ by
separation. If there is a join between $X,Y$, take it for both
demands it meets. Take an $\SSR$ at the remaining demand of $X$.
If it also serves the last demand of $Y$ we are done. Otherwise one
of the two or more contacts there avoids it by Lemma~\ref{lem:sep}.
Both choices avoid the join.

Suppose there is no join. If $X,Y$ are vertex-disjoint, take any two
$\SSR$ choices, one per demand of $X$. Every edge of either choice has
an endpoint in $X$. A contact at $Y$ hitting either must have its tip
in $X$. On each demand at most one tip can lie in $X$, by $K_4$-freeness, so
both demands retain a choice.

Finally suppose $X,Y$ meet at $o$. Every $\SSR$ tip chosen at $X$
lies outside $Y$. On a demand through $o$ a tip in $Y$ would give
a join, and on the other edge of $X$ it would see all of $X$.
Hence each choice can obstruct a contact at $Y$ only along the edge
from $o$ to its tip, and only if its demand contains $o$. This edge
can obstruct at most one contact in the two lists together, by
separation and the fact that it lies outside $Y$.
If both demands of $X$ contain $o$, at least one has two $\SSR$
choices by Lemma~\ref{lem:switch}. Choose on the other demand first.
If it obstructs one entry of a two-entry list at $Y$, avoid the tip
of the other entry with the flexible choice. Longer lists survive
both choices. This completes the required packing.
\end{proof}

\begin{lemma}[Intersection]\label{lem:inter}
Call two active owners neighbors if a join connects them.
There is at most one join between them, and every option pair of one
meets every option pair of the other. Moreover, if a single has an
$\SPR$ at a book $B$ and its other demand is joined to an active
owner, every option pair of that owner contains $B$.
\end{lemma}
\begin{proof}
Write $X,Y$ for the singles, with $Y$ active. Delete both and insert
the joining $\SSR$, leaving a deficit of three. Two joins cannot share
a demand, by separation on the other single. A second join would
therefore allow its insertion and that of an option of $Y$ after two
shrinks, recovering $6-2=4$. This also excludes a second join when
only $Y$ is active.

Suppose we can choose disjoint option pairs, or prescribe the $\SPR$
at $X$ and choose a pair of $Y$ avoiding $B$. On the remaining demand
of $X$ take any contact in the first case and the prescribed one in
the second. It avoids the remaining demand of $Y$. Choose a contact
there avoiding the first by Lemma~\ref{lem:sep}. Both avoid the join.

Each side now recovers two points. For an $\SPR$, shrink its book
and insert the contact, omitting that side's option. For an $\SSR$,
insert the option after two shrinks and recover at least one more
point from the contact. The book sets used by opposite sides are
disjoint by Lemma~\ref{lem:switch} and our supposition. The inserted
triangles cannot interfere across sides, since they use different
gates and different single edges, and the chosen contacts are disjoint.
An $\SSR$ partner outside the deleted singles can be used twice by
the recovery rule. This gives four points, a contradiction.
\end{proof}

\section{A fixed set of omissions}\label{sec:short}

We first prove Theorem~\ref{th:lean}. We want to leave some demands
unprotected when they cross a cut. A set $Q$ of demands of active
owners is \emph{safe} if none has an $\SPR$ and no two are joined.
Write $q_0=|Q|$. The subscript distinguishes demands here from the
owners counted in Section~\ref{sec:cores}.

\begin{lemma}[Selection]\label{lem:safe}
There is a safe set $Q$ and an option cover of size $p_0$ with
$p_0\le h$ and $p_0\le2q_0$.
\end{lemma}
\begin{proof}
Buying a book means buying its option gates, costing at most two.
At each step select safe demands and spend at most two edges per
selected demand. Retire the selected owners and all owners joined
to a selected demand, covering every option of each retired owner.
Keep the original option lists on the remaining owners. This ensures that no later selection can conflict with an earlier one.

If an owner has an $\SPR$, buy its book and select just the other
demand. Lemmas~\ref{lem:switch} and~\ref{lem:inter} give the required
coverage. Once no $\SPR$ remains, we may take both demands of each
owner in an independent set, at a budget of four edges per owner.

If an owner has a pair $P$ meeting every pair of its own, buy the two
books of $P$ and take both demands. Intersection covers its neighbors
as well. Otherwise every pair at every remaining owner has a disjoint
partner at that owner. Pick an owner $U$. With at most two neighbors
we take both demands of $U$ and buy the blanks of $U$ and its neighbors.

If $U$ has at least three neighbors, fix disjoint pairs $P,P'$ of $U$ and
a book $B\in P$. Each neighbor has two disjoint pairs, both meeting
$P$ and $P'$. Thus it has a pair $\{B,C\}$ with $C\in P'$.
Two neighbors have the same such pair $R$. They are nonadjacent,
since a disjoint partner of $R$ at one would violate intersection
with $R$ at the other. Take all four of their demands and buy the
books in $P\cup R$. The pair $P$ covers the two neighbors' own
options and $R$ covers all options at their neighbors.

This exhausts the owners at cost at most $2q_0$. If cheaper, replace
the purchases by all active blanks, costing at most $h$.
\end{proof}

\begin{lemma}[Gate triangles]\label{lem:nine}
Two disjoint $\PPP$ triangles sharing a book use opposite pages in
some common book. All $\PPP$ triangles can be covered at cost at most $9t$
for some $t$ with $s+a+t\le\nu$.
\end{lemma}
\begin{proof}
Each triangle uses three distinct books. Without opposite pages,
at most five shrinks would allow both insertions for six points.
Take a maximal collection of $t$ such triangles with pairwise disjoint
book sets. For each, buy its three gates and the six gates on the
opposite pages of its books. This hits every triangle sharing a book
with it, by the first assertion. Keep the $t$ triangles, all singles
and one page of each book avoiding the chosen gate if present.
These form a packing.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:lean}]
By Lemmas~\ref{lem:base}, \ref{lem:safe} and~\ref{lem:nine},
\begin{equation}\label{eq:shortdet}
              \tau\le2h+3(u+v)+a+p_0+9t.
\end{equation}
Independently give each vertex a fair binary color. An edge
\emph{crosses} if its ends differ. Buy every spine and all
monochromatic single edges and gates. Also buy both demands of each
strong single except those in $Q$, and every weak busiest edge.

Every triangle has a monochromatic edge. A miss must therefore be a
contact with both nonred edges crossing. By safety it involves a weak
secondary. For each such secondary buy the red edge of its contact
if both nonred edges cross. This costs at most $1/4$ in expectation
per secondary. Averaging gives
\[
 \tau\le 3a+\tfrac32s+\tfrac12(2h-q_0+u+v)+\tfrac14v,
 \qquad 4\tau+2q_0\le 10h+8u+9v+12a.
\]
Twice the last inequality plus three times \eqref{eq:shortdet} yields
\[
  11\tau+4q_0\le26h+25u+27v+27a+3p_0+27t.
\]
Since $3p_0\le h+4q_0$ and $s+a+t\le\nu$, the result follows.
\end{proof}

\section{A common book for competing owners}\label{sec:cores}

We return to the base cover. Instead of forbidding joins among
selected demands, we shall bound how many there are.
For an active owner $U$ let $\I(U)$ be its \emph{core}, the intersection
of all its option pairs. It has size at most two and can be empty.
Lemma~\ref{lem:inter} allows the common book to depend on the two
options we compare. The next lemma removes that dependence.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,every node/.style={inner sep=2pt}]
\begin{scope}
  \node[panel] at (2.6,3.24) {A single with an option};
  \coordinate (a) at (2.35,1.26);
  \coordinate (b) at (4.72,2.38);
  \coordinate (x) at (4.72,.14);
  \coordinate (z) at (1.15,2.38);
  \coordinate (w) at (1.15,.14);
  \coordinate (d) at (-.05,1.26);
  \fill[sea!7] (a)--(z)--(d)--(w)--cycle;
  \fill[blueink!6] (a)--(b)--(x)--cycle;
  \draw[gate] (a)--(z)--(d)--(w)--cycle (z)--(b);
  \draw[spine] (d)--(a);
  \draw[single] (a)--(b) node[midway,below right,font=\small] {blank} --(x)--cycle;
  \draw[rededge] (x)--(w);
  \foreach \v/\pos in {a/below,b/right,x/right,z/above,w/below,d/left}
    \node[pt,label distance=1pt,label=\pos:$\v$] at (\v) {};
  \node[tag] at (2.46,-.61) {$ad[z,w]$ \quad option $abz$ \quad contact $axw$};
\end{scope}
\draw[ink!22] (6.04,-.69)--(6.04,3.38);
\begin{scope}[xshift=7.0cm]
  \node[panel] at (2.9,3.24) {Core incidences at load four};
  \foreach \i/\xx in {1/0,2/1.4,3/2.8,4/4.2,5/5.6}{
    \draw[sea!80!black,thick] (\xx,1.49)--(2.8,.15);
  }
  \draw[clay,line width=.9pt] (0,1.9) to[bend left=43] node[above,font=\small] {join} (1.4,1.9);
  \foreach \i/\xx in {1/0,2/1.4,3/2.8,4/4.2}
    \node[draw=blueink,fill=blueink!7,circle,minimum size=8mm,text=blueink] at (\xx,1.76) {$U_{\i}$};
  \node[draw=ink,dashed,circle,minimum size=8mm,fill=white] at (5.6,1.76) {$U_5$};
  \node[tag] at (5.6,2.58) {skipped};
  \node[draw=sea,fill=sea!8,minimum width=1.55cm,minimum height=.6cm] at (2.8,.15) {book $B$};
  \node[tag] at (2.8,-.61) {At most two gates cover all five owners.};
\end{scope}
\end{tikzpicture}
\caption{Left, book $ad[z,w]$ and gate $bz$ of a second book; the tips
$z,w$ cannot be adjacent. The dashed red edge completes a contact using
the gate opposite $az$ at $a$. Right, a schematic of five cores
containing $B$. Four selected owners suffice to pay for the gates, even
if further owners use $B$ in every option.}
\label{fig:book}
\end{figure}

\begin{lemma}[Common book]\label{lem:core}
If $U,V$ are neighboring active owners, then
$\I(U)\cap\I(V)\ne\varnothing$.
\end{lemma}
\begin{proof}
Write $U=abx$ with blank $ab$. Its option pairs are edges of a
bipartite graph on books, partitioned according to the endpoint
$a$ or $b$ where a book meets $U$. A pairwise intersecting family
of such edges has a common endpoint, since otherwise three of them
form a triangle.

Suppose the two cores are disjoint. If a core is empty, call its owner
$U$, choose two disjoint pairs there and any pair at $V$. Otherwise
at least one core, say $\I(U)$, has size one, since two cores of size
two are themselves option pairs and would meet by Lemma~\ref{lem:inter}.
Choose two distinct pairs of $U$ and a pair of $V$
avoiding their common book. In either case Lemma~\ref{lem:inter}
forces the pair of $V$ to consist of books $C,D$, one exclusive to
each of the two chosen pairs of $U$.

Label the chosen options as follows. The blank of $V$ is $cd$.
The entries give the gate supplied by the indicated book in each row.
\[
\begin{array}{c|cc}
 & C & D\\ \hline
 U\text{ with options }abz,abw & az & iw\quad(i=a\text{ or }b)\\
 V=cdy\text{ with option }cdt & ct & dt
\end{array}
\]
Neither $z$ nor $w$ belongs to $V$. Indeed $V$ meets $U$, whereas
each of $z,w$ has two gates and a nonedge to $U$. Also $t\ne z$,
since otherwise $D$ contains the adjacent vertices $i,z$ and hence
the edge $iz$, already in the first pair of $U$. Similarly $t\ne w$.
We exclude the two possible placements of $iw$.

\casehead{Both gates at the same endpoint, $i=a$.}
If $t=a$, then $ac,ad$ are gates and $y$ misses $a$. Since
$a$ is outside $V$ and sees the rest of $U$ by single edges,
$V$ cannot meet $U$. If $t\ne a$, both books contain $a,t$. Their edge cannot
belong to both books, so these are the two tips in each. Thus $c,d$
are spine ends joined by gates to $a$, excluding $c,d$ from $U$.
Also $y\ne a$ since $yc$ is a single edge, and $ya$ is absent by
$K_4$-freeness on $a,c,d,y$. Again there is no intersection.

\casehead{Gates at different endpoints, $i=b$.}
Now $t$ is outside $U$, since $C,D$ meet $U$ only at $a,b$
respectively. We cannot have $y=a$ or $y=b$, which would put $yc$
or $yd$ inside a book. Also $c$ can meet $U$ only at $a$, and $d$
only at $b$.

Suppose $c=a$, so $d\ne b$. If $bd$ is a gate of $D$, the triangle
$abd$ has two blanks and a gate, contrary to Lemma~\ref{lem:base}.
If $bd$ is the spine, $w$ sees both its ends and $abdw$ is a
four-clique. If $bd$ is absent, $b,d$ are the tips of $D$ and $w,t$
its spine ends. Then $abwt$ is a four-clique, using $at=ct$.
The case $d=b$ is symmetric.

Only $y=x$ remains. A join at $x$ cannot have red $ac$ or $bd$,
as these pairs lie inside books. Suppose by symmetry that $ad$ is
red. Now $ac,bd$ must be absent to avoid four-cliques $acdx,abdx$,
respectively. Thus $a,c$ are the tips of $C$ and $b,d$ those of $D$.
The spine of $C$ is $zt$, and $t$ is a spine end of $D$. Thus $a,b$
both see $z$ by the option $abz$ and both see $t$ in the books.
This gives a four-clique $abzt$.
\end{proof}

\begin{lemma}[Isolation]\label{lem:free}
An active owner with an $\SPR$ has a unique option. Its demand without
an $\SPR$ has no join to an active owner.
\end{lemma}
\begin{proof}
Use the left side of Figure~\ref{fig:book}. By the switch lemma we
may write the owner as $abx$, the option as $abz$, the book as
$ad[z,w]$ and the contact as $axw$ with $xw$ red. The gate $aw$
fixes the opposite gate $az$ at $a$, hence the option.

Suppose $bx$ is joined to an active owner $V$. It contains one of
$b,x$, say $o$. By Lemma~\ref{lem:inter} every option of $V$ uses
$ad[z,w]$. The book vertex on its blank must be $d$. Indeed $a$
already shares a single with $o$, $bz$ is a gate, $xz$ is absent,
$xw$ is red and $bw$ would complete $abxw$.

The gate at $d$ must be $dw$, since $dz$ is the mate of $az$.
Neither $bw$ nor $xw$ is a gate, so $o$ is the extra vertex of $V$.
Write $V=dfo$ with option $dfw$. Since $o$ misses $w$, we have
$o=b$. The join uses $bd$ or $bf$, making $xd$ or $xf$ red. With
$xw$ red and $dw,fw$ gates this gives a forbidden $\mathrm{PRR}$.
\end{proof}

\subsection{Four owners per book}\label{sec:load}

Select active owners greedily, adding one whenever doing so keeps
every book in at most four selected cores. Let $q$ be the number
selected and $k_B$ the number of selected cores containing book $B$,
its \emph{load}. Every skipped owner has a book of load four in its
core. Empty cores are always selected.

Buy the option gates of all full books, those with $k_B=4$. For
each selected owner with no full book in its core buy its blank.
This covers all options. If $b_4$ books are full and $r$ selected
owners use at least one of them in their cores, counting incidences
gives $4b_4\le2r$. The cost $p$ satisfies
\begin{equation}\label{eq:cap}
                 p\le 2b_4+q-r\le q\le h.
\end{equation}
Both demands of each selected owner are \emph{eligible}. In the graph
of joins on these demands, each neighboring owner shares a core book
and contributes only one join. Thus the two degrees $i,j$ at $U$ satisfy
\begin{equation}\label{eq:degrees}
             i+j\le\sum_{B\in\I(U)}(k_B-1)\le6.
\end{equation}
Call an active owner of type I if it has an $\SPR$, and of type II
otherwise. In type I the demand without an $\SPR$ has degree zero
by Lemma~\ref{lem:free}. We fix all selections before coloring.

\section{The random cover}\label{sec:cut}

As in Section~\ref{sec:short}, color the vertices independently with
two equally likely colors. Always buy every monochromatic nonred edge.
Initially promise to buy even the crossing edges among the spines,
strong demands and weak busiest edges. A contact is \emph{exposed}
when both nonred edges cross. Allow $1/4$ edge per weak secondary
to repair its contact on exposure. The starting budget is
\begin{equation}\label{eq:budget}
 \tfrac32s+2a+a+\tfrac12(2h+u+v)+\tfrac14v
                 =\tfrac52h+2u+\tfrac94v+3a.
\end{equation}
\subsection{Simultaneous spine savings}\label{sec:spines}

Keep a crossing spine precisely when some triangle on it contains red
and has every nonred edge crossing. On a $\mathrm{BBR}$ with both
spines crossing, keep both. Triangles on spines are therefore covered.

Set $\sigma_B=0$ if book $B$ has a $\mathrm{BRR}$ on its spine.
Otherwise each of the $m_B$ triangles with red on that spine tests one
other nonred edge. Given the colors on a crossing spine, the distinct
tips give $m_B$ independent fair tests. The expected saving is
\begin{equation}\label{eq:spine}
              \sigma=\sum_B\sigma_B,\qquad
  \sigma_B=2^{-1-m_B}\quad\text{in the absence of a $\mathrm{BRR}$.}
\end{equation}

\begin{lemma}\label{lem:positive}
Every book used in an option has $\sigma_B>0$. In particular $q>0$
implies $\sigma>0$.
\end{lemma}
\begin{proof}
Suppose an option uses a gate on a page of $B$ and there is a
$\mathrm{BRR}$ on its spine. Replace that page by the $\mathrm{BRR}$.
This preserves both criteria of optimality. The new tip misses the
discarded tip and has red edges to the spine ends before replacement.
It lies outside the owner, since its edge to the owner's vertex
in the book is either absent or red.

On each demand of the owner, at most the contact with this new tip can
lose its red edge. A surviving contact whose gate became red would be
an impossible $\mathrm{SRR}$. Thus both demands still have contacts,
while the option itself now gives an $\SPR$ on the blank. Three
demands are impossible.
\end{proof}

\subsection{Random priorities and repairs}\label{sec:priority}

Independently of the colors, order the eligible demands uniformly at
random. Withdraw the purchase of a crossing eligible demand if it
comes before every crossing neighbor and the gate of its possible
$\SPR$ is monochromatic. We call this last test a \emph{guard}.
Every crossing neighbor participates in the comparison, even one
failing its own guard. Thus joined demands cannot both withdraw,
and the gate covers the $\SPR$ of a withdrawn demand.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,every node/.style={inner sep=1.5pt},
  rank/.style={circle,fill=white,draw=blueink,minimum size=.63cm,text=blueink},
  dot/.style={circle,draw=ink,fill=white,minimum size=.19cm,inner sep=0pt}]
\foreach \xx in {4.32,9.42} \draw[ink!24] (\xx,-.45)--(\xx,2.9);
\begin{scope}
  \node[panel] at (1.89,2.65) {Priority on a path};
  \draw[ink,thick] (.45,1.65)--(3.33,1.65);
  \node[rank] at (.45,1.65) {$3$};
  \node[rank,fill=sea!10,draw=sea,text=sea] at (1.89,1.65) {$1$};
  \node[rank] at (3.33,1.65) {$2$};
  \draw[sea,thick,-{Stealth[length=1.6mm]}] (1.89,1.28)--(1.89,.76);
  \node[tag] at (1.89,.51) {omit rank $1$};
  \node[tag] at (1.89,-.15) {all three cross};
\end{scope}
\begin{scope}[xshift=6.87cm]
  \node[panel] at (0,2.65) {Gate--red matching};
  \draw[ink!65,thick] (-1.05,2)--(1.05,1.24) (-1.05,1.24)--(1.05,.48);
  \draw[blueink,line width=1.5pt] (-1.05,2)--(1.05,2) (-1.05,.48)--(1.05,.48);
  \foreach \i/\yy in {1/2,2/1.24,3/.48}{
    \node[dot,label={[label distance=3pt]left:$g_\i$}] at (-1.05,\yy) {};
    \node[dot,label={[label distance=3pt]right:$r_\i$}] at (1.05,\yy) {};
  }
  \foreach \xx/\yy in {-1.05/2,1.05/.48}
    \draw[sea,very thick] (\xx,\yy) circle[radius=.18cm];
  \node[tag] at (0,-.15) {group at $g_1$ and $r_3$};
\end{scope}
\begin{scope}[xshift=11.9cm]
  \node[panel] at (0,2.65) {Spine saving};
  \draw[spine] (-1.28,.6)--(1.28,.6);
  \draw[single] (-1.28,.6)--(0,2.05) node[midway,above left] {$\mathrm S$};
  \draw[rededge] (0,2.05)--(1.28,.6) node[midway,above right] {$\mathrm R$};
  \node[dot,fill=ink] at (-1.28,.6) {};
  \node[dot,fill=ink] at (0,2.05) {};
  \node[dot] at (1.28,.6) {};
  \node[tag] at (0,-.15) {omit the crossing spine};
\end{scope}
\end{tikzpicture}
\caption{Three decisions in one coloring. Left, ranks on a path of
eligible demands with no guards. Center, the two thick edges form a
maximum matching and the circled vertices a minimum cover.
Right, if this is the only red triangle on the spine, the monochromatic
single edge suffices. Filled and open vertices denote the two colors.}
\label{fig:cut}
\end{figure}

Fix the endpoint colors of a crossing demand. The crossing tests on
the other nonred edges of its contacts are independent fair bits,
one per distinct tip. With $j$ eligible neighbors and $b\in\{0,1\}$
guards the unconditional withdrawal probability is
\begin{equation}\label{eq:g}
 g_b(j)=\frac1{2^{j+1+b}}\sum_{r=0}^j\binom jr\frac1{r+1}
        =\frac{1-2^{-j-1}}{(j+1)2^b}.
\end{equation}
Indeed among $r$ crossing neighbors and the demand itself each rank
is equally likely to come first. The sum uses
$\binom jr/(r+1)=\binom{j+1}{r+1}/(j+1)$.

\begin{lemma}[Grouped repairs]\label{lem:group}
For $m\ge1$ distinct contacts sharing a nonred edge or sharing a red
edge, buy the common edge if any contact is exposed. This costs
$(1-2^{-m})/2$ in expectation, saving at least $(m-1)/8$ against
$m$ separate quarter-edge allowances.
\end{lemma}
\begin{proof}
A common nonred edge must cross for exposure, and a common red edge
must be monochromatic. In either case, given the required endpoint
colors, the $m$ remaining vertices give independent fair tests.
After the first contact each increment costs at most $1/8$.
\end{proof}

\subsection{The credit at an eligible demand}

Use units of $1/N$ edge. We aim to save $W$ units per weak secondary
and $K$ units per selected owner, where
\[
                   N=344064,\qquad W=38578,\qquad K=124594.
\]
In particular $W<N/8=43008$. We first account for weak secondaries
whose unique contact is an $\SSR$.

Two secondaries joined to each other need just one repair on exposure,
saving $N/4\ge2W$ units between them. If the partner is an ineligible
strong demand or a weak busiest edge, save the entire $N/4$ allowance.
In Section~\ref{sec:weak} each such busiest edge will be kept or
explicitly bought on exposure.

Now suppose $m\ge1$ secondaries are joined to the same eligible demand
$e$. Buy $e$ back once if it was withdrawn and any of these secondaries
crosses. Their tips at $e$ differ from all its priority and guard tips.
With $g=g_b(j)$ the expected cost is $g(1-2^{-m})$. The first
secondary costs $g/2$ and each later one costs at most $1/8$, since
$g\le1/2$. The first secondary thus leaves $N(g/2+1/4)-W$ units
after its share is reserved. Each further one adds at least $N/8-W$.
With no secondary the full $Ng$ is saved. In all cases we retain
\begin{equation}\label{eq:pay}
 P_b(j)=\left\lfloor\min\left\{Ng_b(j),\
         N\bigl(g_b(j)/2+1/4\bigr)-W\right\}\right\rfloor .
\end{equation}
\begin{center}
\small
\begin{tabular}{@{}crrrrrrr@{}}
\toprule
$j$ & 0 & 1 & 2 & 3 & 4 & 5 & 6\\
\midrule
$P_0(j)$ &133454&111950&97614&80640&66662&56448&48768\\
$P_1(j)$ &86016&64512&50176&40320&33331&28224&24384\\
\bottomrule
\end{tabular}
\end{center}

\subsection{How much can a book receive?}

A weak secondary with an $\SPR$ will be harder to pay for when its
book has high load. Set aside $D_k$ units from each selected owner
using a load-$k$ book in its core. Put
\begin{equation}\label{eq:debit}
 (D_0,D_1,D_2,D_3,D_4)=(0,0,17746,18663,16622),\qquad
 D_*=\sum_B k_BD_{k_B}.
\end{equation}

\begin{lemma}\label{lem:owner}
The two credits of each selected owner $U$ sum to at least
$K+\sum_{B\in\I(U)}D_{k_B}$.
\end{lemma}
\begin{proof}
Pad the core with fictitious books of load one to reach two entries.
For type II the table gives $P_0(j)+14112j\ge122976$. Adding this for $i$ and $j$ when $i+j\le5$ gives at least $175392$,
against a requirement of at most $K+2D_3=161920$. For $i+j=6$ both loads
are four by \eqref{eq:degrees}, and the comparison is $161280\ge157838$.

For type I one credit is $P_0(0)$ by isolation. If the guarded
degree is at most four the sum is at least $166785$. At five,
one load must be four, giving $161678\ge159879$. At six both are
four and we have equality,
\[
             133454+24384=124594+2\cdot16622.\qedhere
\]
\end{proof}
Thus $Kq$ is already saved and $D_*$ is available for the remaining
secondaries. The next step explains the rates in \eqref{eq:debit}.

\section{Weak singles with a gate contact}\label{sec:weak}

We still need $W$ units for each weak secondary with an $\SPR$.
Its busiest edge and its secondary will be treated together.

\casehead{At most two contacts on the busiest edge.}
Cancel the promise on that edge and buy it on exposure of any of
its contacts. Lemma~\ref{lem:group} gives cost at most $3/8$ against
the crossing allowance of $1/2$. This saves at least $N/8$ units.
Repair the secondary itself on exposure from its own allowance.

\casehead{A join to an $\SSR$ secondary.}
Among the remaining owners, set aside those whose busiest edge has
such a join. Keep the busiest promise and repair the $\SPR$ from its
quarter-edge allowance. Transfer $W$ units from one joined secondary's
$N/4$ saving. At least $W$ remains there, and the donors are distinct
because each secondary has just one contact.

Call the remaining owners \emph{high}. Their busiest edges have at least
three contacts. An $\SPR$ on a busiest edge must use the page opposite
the secondary gate in the same book. Otherwise deleting the owner and
shrinking at most two books would permit both insertions, a strict gain.
The book meets the owner at just one vertex, with at most one gate
of that opposite page there. Hence the busiest edge has at most one
$\SPR$ and at least two $\SSR$ choices.

\subsection{A bipartite cover and the remaining conflicts}

\begin{lemma}\label{lem:high}
At most one gate per page occurs in the secondary contacts of high owners.
\end{lemma}
\begin{proof}
Suppose two such contacts use mates. They are disjoint by
Lemma~\ref{lem:sep} on the common page. Delete the first owner,
shrink the book to free the two gates and insert its secondary
contact. Attach a busiest $\SSR$ of the first owner avoiding the
second contact. This is possible by separation, since that contact
does not contain the first busiest edge. Its partner single survives
the deletion. The change in score is $-3-1+3+1=0$ and the group
count is unchanged.

The second gate is now red. The second contact's original red edge
is still red, and its single edge remains a single edge or becomes
a gate, since it was not the attachment spine. This is a forbidden
$\mathrm{SRR}$ or $\mathrm{PRR}$.
\end{proof}

Form a bipartite graph with gates on the left and red edges on the
right. Each high secondary contact joins its gate to its red edge,
as in Figure~\ref{fig:cut}. Two edges determine a triangle, so this
graph is simple. Take a maximum matching $M$ and a vertex cover of
size $|M|$ by K\"onig's theorem. To see the latter directly,
start at unmatched left vertices and follow unmatched edges forward
and matched edges backward. No unmatched right vertex is reached,
or the matching augments. The unreached left vertices and reached
right vertices cover all edges and include exactly one endpoint of
each matched edge, with no unmatched vertices.

Assign each contact to one incident cover vertex. Buy the common
edge of each group on any exposure. For $m$ high owners this saves
at least $(m-|M|)/8$ edges by Lemma~\ref{lem:group}, enough for
$W$ units per unmatched owner. All $m$ contacts have been covered,
including the matched ones. Call the matched owners
\emph{representatives}. Their secondary gates are distinct and their
secondary reds are distinct. By Lemma~\ref{lem:high} a book supplies
at most two representatives.

Two representatives \emph{conflict} if their busiest edges are joined.
Their secondary books must then coincide. Otherwise delete both owners
and insert the join and both secondary contacts after two shrinks.
The join avoids each contact by separation. The contacts are disjoint
by the matching and their different single edges. The gain is
$9-6-2=1$. Consequently the conflict graph is a matching together
with isolated vertices.

\subsection{Releasing a representative's busiest edge}

For such an edge $e$ write $B$ for its secondary book. Let $t_e$ count
its joins to eligible demands, and let $\ell_e\in\{0,1\}$ count its
$\SPR$ contacts. Every join counted in $t_e$ forces $B$ into the
selected owner's core by Lemma~\ref{lem:inter}. Two such joins to
the same owner would use different demands there and yet share $e$,
contrary to separation. Hence
\begin{equation}\label{eq:t}
                              t_e\le k_B\le4.
\end{equation}

Request withdrawal of the promise at $e$ if $e$ crosses and the
$t_e+\ell_e$ partner edges just listed are all monochromatic.
These partners are eligible demands or the gate of the $\SPR$.
Distinct tips give request probability $r_e=2^{-1-t_e-\ell_e}$.
Grant every request except that if both ends of a conflict request,
grant just one.

\begin{lemma}\label{lem:pair}
For a conflict $e,f$ the requests are independent. The expected number
of grants is at least the sum of $r-r^2/2$ over their two request
probabilities.
\end{lemma}
\begin{proof}
Write $e=cu$, $f=cv$, with $uv$ red. The mutual join is not tested,
so every tested tip is outside $cuv$. A tip tested on both sides
would see $c,u,v$. Conditional on the color of $c$, the two events
therefore use disjoint sets of remaining colors, and their probabilities
are unchanged. The expected number of grants is $r_e+r_f-r_er_f$.
Now use $2r_er_f\le r_e^2+r_f^2$.
\end{proof}

An isolated representative satisfies the same individual estimate.
Since $r-r^2/2$ increases on $[0,1]$, we may use $r=2^{-2-t}$ at
$t=t_e$. The guaranteed credits and the load comparison are
\begin{equation}\label{eq:rate}
 R_t=N(2^{-2-t}-2^{-5-2t}),\qquad 2W\le2R_t+kD_k
                          \quad(0\le t\le k\le4).
\end{equation}
Indeed $R_t\ge R_k$ and $2W=77156$. The entries are
\begin{center}
\begin{tabular}{@{}lrrrrr@{}}
\toprule
$k$ & 0 & 1 & 2 & 3 & 4\\
\midrule
$R_k$ &75264&40320&20832&10584&5334\\
$kD_k$ &0&0&35492&55989&66488\\
$2R_k+kD_k$ &150528&80640&77156&77157&77156\\
\bottomrule
\end{tabular}
\end{center}
Pool the grants at each book $B$. If $m_B'$ representatives use it,
let $G_B$ be their total expected grant saving in units of $1/N$.
Since every conflict lies within one book, Lemma~\ref{lem:pair} and
the isolated case give $G_B\ge\sum_{e\text{ at }B}R_{t_e}$. Summing
\eqref{eq:rate} at $B$ gives
$m_B'W\le G_B+(m_B'/2)k_BD_{k_B}\le G_B+k_BD_{k_B}$, since
$m_B'\le2$. Summing over books proves that $D_*$ suffices.

\subsection{Compatibility of the purchases}

All decisions use the original color tests. Every triangle without
red has a monochromatic edge, and the spine rule handles every red
triangle on a spine. Consider an exposed contact. A released
representative cannot have an exposed $\SPR$ or a join exposed
against an eligible demand, and has no $\SSR$ secondary partner.
Its other joins are covered by a retained promise, by the repair
for a short list, or by the ungranted end of a conflict. A withdrawn
eligible demand cannot lose its guard or meet another withdrawal on
an eligible join. Its exposed secondary partners trigger the purchase
back. The paired and grouped repairs cover the remaining secondaries.
Counting an edge more than once can only overestimate the cost.

From \eqref{eq:budget} we have saved $\sigma$ edges and at least
$Kq+Wv$ units. Some coloring and order attain at most the mean, so
\begin{equation*}\label{eq:C}
 N(\tau+\sigma)+124594q\le860160h+688128u+735566v+1032192a .
 \tag{C}
\end{equation*}
We can also run the cut with no eligible demands. There are then
no priority repayments, $t_e=0$ for every representative and
$R_0>N/8$. The short-list and grouping estimates still suffice at
$W=N/8$, and a transfer divides $N/4$ equally. This gives
\begin{equation}\label{eq:aux}
               \tau+\sigma\le\tfrac52h+2u+\tfrac{17}{8}v+3a.
\end{equation}

\section{Seven gates per packed triangle}\label{sec:seven}

The deterministic cover still has to meet the $\PPP$ triangles.
Lemma~\ref{lem:nine} spends nine gates per packed triangle. Shi's
Theorem~11.1 \cite{shi} states the stronger $6d$ estimate for ordinary
books, which include every book here. We give a shorter self-contained
argument for the $7d$ estimate sufficient for our comparison (note that
even eight would leave the two cost inequalities compatible with
$a=4$, $d=1$, $\tau=12$, $\sigma=0$ and all single counts zero, giving
$\nu=5$ and the exact threshold $12/5$, whereas replacing $7d$ by $6d$
leaves the final constant unchanged). We reduce the cost to seven by
updating the choice of triangle after every purchase.

\begin{lemma}[Mates]\label{lem:mate}
If a gate's mate occurs in a $\PPP$ triangle, the gate itself
occurs in at most one $\PPP$ triangle.
\end{lemma}
\begin{proof}
Suppose $xau$ and $xbv$ use mates $xa,xb$ on the page with spine
$ab$. Neither third vertex is the other spine end, and $u\ne v$
since otherwise $abxu$ is a four-clique. These disjoint triangles
must use opposite pages in some common book by Lemma~\ref{lem:nine}.
That book can only supply $xu,xv$. Pairing $au$ with $bv$, $au$
with $xv$, or $xu$ with $bv$ would put both endpoints of $ab$, $ax$
or $bx$, respectively, inside another book. Since $xu,xv$ share
$x$ on opposite pages, $x$ is a spine end. Fixing $xbv$ now
determines $xu$ as the opposite gate at $x$ to $xv$.
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,every node/.style={inner sep=1.7pt}]
\begin{scope}[xshift=2.45cm]
  \coordinate (x) at (0,1.45);
  \coordinate (a) at (-1.85,2.75);
  \coordinate (b) at (1.85,2.75);
  \coordinate (u) at (-1.85,.28);
  \coordinate (v) at (1.85,.28);
  \coordinate (d) at (0,-.68);
  \fill[sea!10] (a)--(x)--(u)--cycle;
  \fill[blueink!8] (b)--(x)--(v)--cycle;
  \draw[spine] (a)--(b) (x)--(d);
  \draw[gate] (a)--(u)--(x);
  \draw[single] (x)--(b)--(v)--(x);
  \draw[clay,line width=1.1pt,dashed] (a)--(x) node[midway,above right,font=\small] {omit};
  \draw[ink!70] (u)--(d);
  \draw[ink!80,densely dotted,line width=1.25pt] (d)--(v);
  \foreach \z/\pos in {a/left,b/right,u/left,v/right,d/below}
    \node[pt,label=\pos:$\z$] at (\z) {};
  \node[pt,label=above:$x$] at (x) {};
\end{scope}
\draw[ink!25] (5.6,-.87)--(5.6,2.93);
\begin{scope}[xshift=6.22cm]
  \node[panel,anchor=west] at (0,2.61) {Maximum marks among remaining triangles};
  \foreach \yy/\txt/\n/\opp/\cost in {1.75/none/3/3/6,.75/one/2/5/7,-.25/two or more/1/6/7}{
    \node[tag,anchor=west] at (0,\yy) {\txt};
    \foreach \i in {1,2,3}{
      \draw[ink!40,line width=2pt] (2.45+.26*\i,\yy-.21)--++(0,.42);
      \ifnum\i>\n\else\draw[sea,line width=2.4pt] (2.45+.26*\i,\yy-.21)--++(0,.42);\fi}
    \node[text=ink] at (3.66,\yy) {$+$};
    \foreach \i in {1,...,6}{
      \draw[ink!35,line width=2pt] (3.8+.26*\i,\yy-.21)--++(0,.42);
      \ifnum\i>\opp\else\draw[blueink,line width=2.4pt] (3.8+.26*\i,\yy-.21)--++(0,.42);\fi}
    \node[anchor=west] at (5.91,\yy) {$\le \cost$};
  }
  \node[tag] at (2.98,-.91) {chosen};
  \node[tag] at (4.77,-.91) {opposite};
\end{scope}
\end{tikzpicture}
\caption{The one-mark case. The chosen $xau$ and the witness $xbv$
use mates at $x$. Thus $xu,xv$ lie on opposite pages of a second
book with spine $xd$. The dotted gate $dv$ cannot occur in a remaining
$\PPP$, since it would give the witness a second mark. The bars count
the maximum purchases in each case.}
\label{fig:marks}
\end{figure}

\begin{proposition}\label{prop:seven}
All $\PPP$ triangles can be covered with at most $7d$ gates.
\end{proposition}
\begin{proof}
At each step mark a gate if its mate occurs in a remaining $\PPP$.
Choose a remaining triangle with as many marked gates as possible.
Remove every triangle sharing a book with it, including the chosen
triangle itself. Buying the three chosen gates and the still used
gates on the three opposite pages suffices, as in Lemma~\ref{lem:nine}.
We reduce this list before buying.

\casehead{At least two marks.}
Omit two marked gates. Each occurs only in the chosen triangle by
Lemma~\ref{lem:mate}, and its third gate is bought. This costs at
most $1+6=7$.

\casehead{One mark.}
Omit the marked gate $xa$ in Figure~\ref{fig:marks}. The witness
$xbv$ is still present at the start of this step. On the page
opposite $xu$ the gate $xv$ occurs, but its mate cannot occur.
Otherwise $xbv$ has two marks, on $xb$ and $xv$, contradicting
maximality of the chosen mark count. Hence at most $2+5=7$ gates
are needed.

\casehead{No marks.}
Each opposite page supplies at most one used gate. The cost is at
most $3+3=6$.

Recompute all marks after removal. The chosen triangles have disjoint
book sets. As in Lemma~\ref{lem:nine} they extend the packing of
$s$ singles and one suitable page per book, so there are at most
$d$ steps.
\end{proof}

Adding the base cost and the option purchases of \eqref{eq:cap} gives
the deterministic inequality
\begin{equation*}\label{eq:D}
                    \tau\le2h+3(u+v)+a+p+7d .
 \tag{D}
\end{equation*}

\section{Combining the estimates}\label{sec:finish}

\begin{proof}[Proof of Theorem~\ref{th:main}]
Add $148313$ times \eqref{eq:D} to \eqref{eq:C} and use
$\nu=h+u+v+a+d$. Collecting the terms gives
\begin{equation}\label{eq:slack}
\begin{split}
 492377\,\tau &+23719(h-q)+47438u+142314d\\
              &+148313(q-p)+344064\,\sigma\ \le\ 1180505\,\nu .
\end{split}
\end{equation}
All the extra terms are nonnegative by \eqref{eq:cap}.
Suppose $\nu>0$. If $q>0$, Lemma~\ref{lem:positive} gives
$\sigma>0$. Otherwise equality in the theorem would require
$h=u=d=0$. If $v>0$, \eqref{eq:aux} improves \eqref{eq:C}
strictly, since $17N/8=731136<735566$. If $v=0$ as well, then
\eqref{eq:D} gives $\tau\le a=\nu$. In every case the integer sides
differ by at least one. The two comparisons follow
from $199\cdot492377-83\cdot1180505=1108$ and
$12\cdot83-5\cdot199=1$.
\end{proof}

\subsection{Where the factor comes from}

Write $w=W/N$ and let $\lambda$ be the multiplier of \eqref{eq:D}
when \eqref{eq:C} is divided by $N$. Equating the coefficients of
a book, a weak single counted in $v$ and a selected strong single
with $p=q=h$ gives
\[
              w=2\lambda-\tfrac34,\qquad K/N=2\lambda-\tfrac12 .
\]
At load four the least sufficient debit per incidence in
\eqref{eq:rate} is $(W-R_4)/2$. For a type I owner with two full
books and six joins the two demands together must therefore give
\[
 \tfrac12-w+\tfrac{127}{1792}\ \ge\
               (2\lambda-\tfrac12)+w-R_4/N .
\]
Here $127/1792=g_1(6)$ and $R_4/N=127/8192$. Equality gives
$\lambda=148313/344064$. Lemma~\ref{lem:owner} checks the other
patterns. The resulting factor $(3+\lambda)/(1+\lambda)$ is below
$12/5$ by exactly $5999/2461885$.

The two cost inequalities alone cannot improve the factor. Set
\[
 h=p=q=a=148313,\quad v=195751,\quad u=d=\sigma=0,\quad
 \tau=1180505 .
\]
Then $\nu=492377$, both \eqref{eq:C} and \eqref{eq:D} are equalities,
and \eqref{eq:aux} holds. These numbers cannot come from a graph,
since $q>0$ forces $\sigma>0$. They describe equality in the numerical
comparison only.

\section{Formal verification and scope}\label{sec:formal}

\paragraph{The integral theorem.}
The Lean~4 proof of Theorem~\ref{th:lean} starts with a
\code{SimpleGraph V} on a finite vertex type, with decidable equality
and adjacency. The hypothesis says that the set of four-cliques is
empty. Triangles are three-cliques, their edges the unordered pairs
of distinct vertices. The cover minimum ranges over subsets of graph
edges hitting every triangle. The packing maximum ranges over families
of three-cliques with pairwise disjoint edge sets. Both extrema are
attained, including on the empty graph.

The declarations \code{Tuza.k4free_eleven_tau_le_27_nu} and
\code{Tuza.exists_cover_eleven_le_27_nu} give the inequality and
a witnessing cover. The proof constructs an optimal family, carries
out the exchanges, selects safe demands and sums over all Boolean
colorings. It requires no input certificate. For the base cover the
formal proof organizes the contacts by the vertices of the missed
triangle. For the page restriction it packs contacts against five
released edges as in Lemma~\ref{lem:page}. The examples
\code{Tuza.example_W5} and \code{Tuza.example_C7sq} certify $(\nu,\tau)=(2,3)$
on the wheel with five rim vertices and $(3,4)$ on the square of
the seven-cycle, respectively.

The development has 4,505 lines in 49 modules. With Lean~4.37.1,
\code{leanchecker} replayed all 49 modules. The dependency audit
covered 699 compiled declarations including private helpers, with
449 public declarations. Only \code{propext}, \code{Classical.choice}
and \code{Quot.sound} were allowed. Neither \code{sorry} nor
\code{native_decide} occurs. To our knowledge this is the first
end-to-end Lean proof of an integral factor below $5/2$ for the
entire $K_4$-free class.

\paragraph{The stronger bound.}
A separate Lean development verifies 18 arithmetic theorems under
the same axiom restrictions, also replayed by \code{leanchecker}.
These include the capacity and gate counts, the priority and load
inequalities with denominators cleared, the combination of the cost
bounds and the strictness implication. For a natural-number version
of \eqref{eq:C} one may round $N\sigma$ up, since all other terms
are integral. The graph exchanges and the interpretation of the
probabilities in Theorem~\ref{th:main} are proved here on paper.

\paragraph{Finite checks.}
The accompanying standard-library verifier uses integers and exact
fractions. It checks all 265 local owner cases, the grant and debit
tables and both linear combinations. A census of the 7,265
isomorphism classes of $K_4$-free graphs on five through eight vertices
tests all 12,403 tied optimal families over 1,426,060 cuts counted
up to complementation on nonisolated vertices. No active owner occurs
in this census. Accordingly, 25 additional examples test the exchanges,
competition and repairs, with sampled cuts above 16 vertices and
exhaustive local probability checks on selected configurations.
An independent computation checks Theorem~\ref{th:lean} on all
1,515,256 labeled $K_4$-free graphs through seven vertices.
These finite checks are supplementary. Neither universal deduction
depends on an enumeration of graphs.

\end{document}